\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A universal quarter bound for packing dijoins},
  pdfauthor={Qian Peng and Peiwei Wu}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cB}{\mathcal B}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\tail}{tail}
\DeclareMathOperator{\head}{head}
\DeclareMathOperator{\diag}{diag}

\title{A universal quarter bound for packing dijoins}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 14, 2026}

\begin{document}
\maketitle

\begin{abstract}
A dijoin meets every nonempty directed cut. We prove that a finite
digraph of minimum directed cut size $\tau$ has at least
$\ceil{\tau/4}$ pairwise arc-disjoint dijoins. Thus nine arcs in
each directed cut suffice for three dijoins. We reserve two colors
on the complement of a random spanning tree, asking for just one
color on each cut according to the position of a root. The main
step bounds the cost of the tree by charging components with
three boundary edges to two laminar families of cuts. A loss in
this count forces a minimum directed cut to separate the tails
of two exits of such a component. We also show that for each
fixed $\tau\ge4$ the best choice of root can leave the fractional
reserve arbitrarily close to $\tau/4$, even in acyclic digraphs
with $\tau$ disjoint dijoins.
\end{abstract}

\section{Directed cuts and the quarter bound}

Let $D=(V,A)$ be a finite digraph. We distinguish parallel arcs and
discard loops, which belong to no cut. The underlying multigraph $G$
has one edge for each arc, and we identify the two ground sets.
A \emph{shore} is a nonempty proper subset of $V$. Write $C(U)$ for
the set of edges with exactly one end in $U$, and $d^+(U),d^-(U)$
for the numbers leaving and entering $U$, respectively. An \emph{ideal}
has no entering arc and a \emph{filter} has no leaving arc. A
\emph{dicut} is the nonempty boundary of an ideal, equivalently of
its complementary filter. A \emph{dijoin} meets every dicut.

When $D$ has a dicut, denote the minimum size of one by $\tau(D)$
and the maximum number of pairwise disjoint dijoins by $\nu(D)$.
We usually suppress $D$. Taking a packing of size $k\ge1$ to be an
indexed family of $k$ pairwise disjoint dijoins, such a packing is
equivalent to a coloring of the arcs with $k$ colors in which every
dicut sees every color. Indeed, the unused arcs of a packing can
receive arbitrary colors, and in a dicut-free component empty classes
satisfy the condition vacuously.

Counting on a smallest dicut gives $\nu\le\tau$. Woodall~\cite{woodall}
conjectured equality. The Lucchesi--Younger theorem~\cite{ly} exchanges
the roles of these two families, equating the minimum size of a dijoin
with the maximum number of disjoint dicuts. Our result concerns the
packing direction proposed by Woodall.

\begin{theorem}\label{thm:A}
Every finite unweighted digraph with at least one dicut satisfies
\[
                    \nu(D)\ \ge\ \ceil{\tau(D)/4}.
\]
In particular, $\tau(D)\ge9$ implies $\nu(D)\ge3$.
\end{theorem}

A strong orientation gives $\nu\ge2$ for $\tau\ge2$
(Section~\ref{sec:branchings}). Theorem~\ref{thm:A} leaves
$3\le\tau\le8$ for three dijoins, including the planar case
at $\tau=3$.

\subsection*{From proportional bounds to one demand per cut}

Cornu\'ejols, Liu and Ravi~\cite[Theorems~1 and~3]{clr} proved a
general bound of $\floor{\tau/6}$, with a polynomial-time algorithm.
They combine a nowhere-zero flow with Edmonds' branchings~\cite{edmonds}.
Orient the underlying edges to support a circulation of magnitudes
in $[1,q-1]$. Conservation on a cut with $x$ edges one way and
$y$ the other gives $x\le(q-1)y$ and $y\le(q-1)x$. Color an arc
according to whether it agrees with this orientation. On a dicut
$C$ there are at least $|C|/q$ arcs of \emph{each} color. For
$\tau\ge2$ the graph has no bridge, so Seymour~\cite{seymour}
allows $q=6$. Retaining the ceiling in the branching step gives
$\ceil{\tau/6}$ in general and, using a four-flow, $\ceil{\tau/4}$
in the plane~\cite{pw}.

A circular flow with $q<6$ improves the comparison at multiples
of six. For a connected bridgeless graph, Jafari~\cite[Theorem~20]{jafari}
shows that the circular flow number satisfies
$F_c\le2+2/(\tau_f-1)$, where $\tau_f$ is the minimum, over
partitions into $j\ge2$ parts, of the number of edges between
parts divided by $j-1$. For $\tau\ge3$ first eliminate mixed
two-edge cuts by Lemma~\ref{lem:mixed} in each weak component with
a dicut. In the resulting $3$-edge-connected graph each partition
has at least $3j/2$ edges between parts, so $\tau_f>3/2$. Thus
one may take $q<6$. The integral color counts give
$\floor{\tau/6}+1$ disjoint dijoins by Lemmas~\ref{lem:pair}
and~\ref{lem:mixed}, hence three at twelve. The bound holds trivially at $\tau=2$.
This deduction also appears in~\cite{flowcalc}. Theorem~\ref{thm:A} gives three at
nine. Our proof is existential.

There is an obstacle to improving the proportion on every cut.
As observed in~\cite{pw}, a universal proportion $1/5$ for
$\tau\ge2$ would imply Tutte's five-flow conjecture. Make the
vertices of a connected bridgeless loopless graph with edges the
sources of its incidence digraph and the edges its sinks.
Every dicut has at least two arcs, by bridgelessness or the
omission of an internal edge sink. Each sink must receive both
colors. Orient its edge from the red supplier to the blue one.
A source set together with all its internal edge sinks tests the
two directional counts of the corresponding cut. By the integral circulation theorem these inequalities suffice
for a flow with bounds $1$ and $4$. We ask for an absolute number
of arcs of just one color per cut.

\subsection*{The rooted problem}

In a weakly connected digraph fix a root $o$. The ideal shores avoiding $o$ form the red
\emph{rows} $\cR$, the filter shores avoiding $o$ the blue rows
$\cB$. Each dicut requests the color of its row, the side away
from $o$. Write $z(F)=\sum_{e\in F}z_e$ and let $\mathcal T(G)$
be the convex hull of the incidence vectors of spanning trees of $G$.

\begin{theorem}\label{thm:B}
Suppose $D$ has minimum dicut size $\tau\ge4$ and its underlying
multigraph $G$ is $3$-edge-connected. For every
root $o$ there are $p\in\mathcal T(G)$ and $a,b\ge0$ such that
\begin{equation}\label{eq:reserve}
 \begin{aligned}
 a+b&=\one-p,\\
 a(C(U))&>(\tau-1)/4 &&(U\in\cR),\\
 b(C(U))&>(\tau-1)/4 &&(U\in\cB).
 \end{aligned}
\end{equation}
There is a red-blue coloring with at least $\ceil{\tau/4}$ arcs
of the requested color on each row.
\end{theorem}

The interval $[a_e,1-b_e]$ has length $p_e$. These lengths allow
a simultaneous choice of edge values with integral divergence.
Cycle rounding then preserves every directed cut sum. Red reverse
arcs help a root reach the ideals, and blue reverse arcs help the
filters reach the root. This is the rooted form~\cite{pw} of the
branching argument of~\cite{clr}.

The difficulty is to leave enough capacity after paying for the
tree. In a minimum spanning tree computation, a component with
two exits and one entrance falls one endpoint short of the four
needed for a quarter bound. Its boundary makes no color
request. To charge it to a directed cut we choose one exit that
controls the heads of both. At a cut receiving several charges
we remove the corresponding pieces of its shore. Each removal
saves boundary arcs, unless the entire shore disappears. Examining
when this exception actually costs a unit gives a structural
condition at multiples of four.

\begin{theorem}\label{thm:C}
Suppose $D$ has a dicut, $4\mid\tau$, $\tau\ge4$ and
$\nu\le\tau/4$. In some weak component of minimum dicut size
$\tau$, eliminate mixed two-edge cuts as in Lemma~\ref{lem:mixed}.
For every root $o$ of the reduced digraph there are five pairwise
disjoint shores $Q$ with $|C(Q)|=3$ having the following property.

For each $Q$, reverse the digraph if necessary so that two arcs
leave $Q$. In this orientation there is an ideal
$\varnothing\ne I\subsetneq Q$ avoiding $o$ with $|C(I)|=\tau$
and containing the tail of exactly one of the two exits of $Q$.
\end{theorem}

In particular $|Q|\ge2$ and the two exit tails are distinct.
Following predecessors in the condensation inside $I$ finds
a source strong component avoiding $o$, a sink component in the
original orientation if we reversed. The five shores can depend
on the root. Each opposite shore contains the other four.
Thus for $4\mid\tau$ a $3$-edge-connected input with at most
four disjoint three-edge shores having at least two vertices on
each side packs at least $\tau/4+1$ dijoins. A failure to pack
three when $\tau\ge8$ forces $\tau=8$ and the configuration of Theorem~\ref{thm:C}.

\subsection*{Scope and related results}

Schrijver~\cite[Theorem~4]{sch82} and Feofiloff and Younger~\cite{fy}
obtained exact packing results when each source reaches each sink
in the acyclic digraph. Abdi, Cornu\'ejols and Zlatin~\cite[Theorems~4.13
and~6.10]{acz} show that for $\tau\ge k\ge2$ one can remove a
dijoin leaving at least $k-1$ arcs of every dicut. They also give
three disjoint dijoins for $\tau\ge3$ when
\[
 \rho(3,D)=\tfrac13\sum_{v\in V}
       \bigl((d^+(v)-d^-(v))\bmod 3\bigr)\le3,
\]
where residues lie in $\{0,1,2\}$ and degrees refer to singletons.
Splitting a remainder into dijoins requires care. Schrijver's
counterexample~\cite{sch80} to the weighted conjecture of Edmonds
and Giles permits unavailable arcs. When each dicut has at least
two available arcs, Abdi, Dalirrooyfard and Neuwohner
\cite[Theorem~2]{adn25} give two available dijoins if all bridges
of the available subgraph belong to at most one weak component.
See also their planar proof for connected, possibly nonspanning
support~\cite[Theorem~1.4]{adn26}. Removing a first dijoin can
defeat these support conditions even in the plane~\cite{pw}.

Sections~\ref{sec:dual}--\ref{sec:rounding} prove Theorem~\ref{thm:B}.
Section~\ref{sec:branchings} proves Theorems~\ref{thm:A} and~\ref{thm:C}.
Section~\ref{sec:limit} measures the cost of the fractional tree
condition, including when the root can be chosen freely.
Appendix~\ref{sec:three} treats three-color formulations independently.

\clearpage
\section{The fractional problem and its dual}\label{sec:dual}

Assume the hypotheses of Theorem~\ref{thm:B}. Consider all triples
$(p,a,b)$ with $p\in\mathcal T(G)$, $a,b\ge0$ and $a+b=\one-p$.
The vectors of row values $a(C(U))$ for $U\in\cR$ and $b(C(U))$
for $U\in\cB$ form a nonempty compact convex set $K\subseteq\RR^m$,
where $m$ is the number of rows. Indeed, this is a linear image
of a closed bounded convex set. Write
\[
               h=\max_{v\in K}\min_{1\le i\le m}v_i .
\]
Assign nonnegative masses $\lambda_U$ to red rows and $\mu_U$ to
blue rows. Put $L=\sum_{U\in\cR}\lambda_U+\sum_{U\in\cB}\mu_U$.
For each edge define the loads
\[
 r_e=\sum_{\substack{U\in\cR\\e\in C(U)}}\lambda_U,\qquad
 s_e=\sum_{\substack{U\in\cB\\e\in C(U)}}\mu_U,\qquad
 w_e=\max\{r_e,s_e\}.
\]
For these weights let
\[
 W=\sum_e w_e,\qquad M=\max_e w_e,\qquad
 B(w)=W-\min_{T\text{ spanning tree}}w(T).
\]
The maximum weighted sum of row values is $B(w)$. For fixed $p$
the objective is $r\cdot a+s\cdot b$, so one assigns $1-p_e$
to a color of larger load on $e$. The remaining minimization of
$w\cdot p$ is attained by a single spanning tree.

\begin{lemma}[Duality and uncrossing]\label{lem:dual}
We have $h=\min_{L=1} B(w)>0$. There is a minimizing choice of
masses for which each positive shore induces a connected subgraph
of $G$, and the positive shores of each color separately are
laminar.
\end{lemma}

\begin{proof}
For $L=1$ the weighted average of the rows is at least their
minimum. Conversely, if $t>h$, the compact convex set $K$ is
disjoint from the closed orthant $t\one+\RR^m_+$. Strictly
separate them by a linear functional, larger on the orthant.
Its coefficients must be nonnegative since the orthant is
unbounded in each positive coordinate direction. Normalizing
them to sum one gives $B(w)<t$. The mass simplex is compact and
$B$ is continuous, being a maximum of finitely many tree-complement
weights. This proves equality and attainment.

Average all spanning trees to obtain $p$. Each edge can be
omitted from some tree because there is no bridge. Thus
$a=b=(\one-p)/2$ is strictly positive on every edge and $h>0$.
At any primal optimum, each row of positive mass in any minimizing
system has value exactly $h$, since the weighted average equals
$h$ and every value is at least $h$. If such a shore were
disconnected, each induced component would be a row of the same
kind. Their boundaries partition its boundary, giving value at
least $2h$, a contradiction.

Among minimizing systems maximize
$\sum_{U\in\cR}\lambda_U|U|^2+\sum_{U\in\cB}\mu_U|U|^2$.
Suppose two positive shores $U,U'$ of the same kind intersect
and neither contains the other. Their intersection and union are
shores of that kind, since the union avoids $o$. On an ideal the
boundary indicator of $xy$ is $\one_U(x)-\one_U(y)$, and on a
filter it is the negative of this difference. Hence the two new
boundary vectors sum to the two old ones. Subtract the smaller
mass $\alpha$ from both original shores and add it to both new
ones. This preserves all loads and increases the auxiliary sum by
$2\alpha|U\setminus U'|\,|U'\setminus U|>0$. This contradiction
gives laminarity, meaning that two sets are disjoint or nested.
\end{proof}

\section{Charging three-edge boundaries}\label{sec:charging}

Keep the hypotheses on $D$ and $G$ from Theorem~\ref{thm:B}. We now allow
any total mass $L>0$, with connected positive shores laminar
separately in each family as in Lemma~\ref{lem:dual}. No relation
between the two laminar families is assumed. To measure the excess
of the row sizes and the difference of the two loads, put
\[
 \begin{aligned}
 S_R&=\sum_{U\in\cR}\lambda_U(|C(U)|-\tau),&
 S_B&=\sum_{U\in\cB}\mu_U(|C(U)|-\tau),\\
 D_0&=\sum_e(2w_e-r_e-s_e)=\sum_e|r_e-s_e|.
 \end{aligned}
\]
Here $D_0$ denotes the load difference to distinguish it from the
digraph $D$. Summing the loads gives
$S_R+S_B+D_0=2W-\tau L$.

\begin{lemma}[Tree estimate]\label{lem:tree}
For every such system of masses,
\begin{equation}\label{eq:tree}
                    4B(w)\ \ge\ (\tau-1)L+2M .
\end{equation}
\end{lemma}

\begin{proof}
First take integer masses. Think of a row of mass $j$ as $j$
separate copies, each with the same boundary. For each integer
$1\le t\le M$ take the spanning subgraph of edges of weight
strictly below $t$. Write $n_t$ for its number of components,
$h_t$ for the number with boundary size three in $G$, and $m_t$
for the number of edges of weight at least $t$, including those
internal to the components. Put $H=\sum_{t=1}^M h_t$.

A tree needs at least $n_t-1$ edges of weight at least $t$.
Kruskal's rule attains equality simultaneously at all levels,
since the forest chosen before level $t$ spans each component
of the light edges. Summing over levels gives
\[
 W=\sum_t m_t,\qquad B(w)=\sum_t(m_t-n_t+1).
\]
If $n_t\ge2$, each component has at least three boundary edges.
Counting endpoints gives $2m_t\ge4n_t-h_t$. If $n_t=1$, then
$h_t=0$ and $m_t\ge1$. Thus, with $J_t=2m_t-4n_t+4+h_t$,
\begin{equation}\label{eq:threshold}
 4B(w)=2W-H+\sum_t J_t,\qquad
 J_t\ge\begin{cases}4& n_t\ge2,\\2& n_t=1.\end{cases}
\end{equation}
This isolates the cost of three-edge boundaries. We prove
\begin{equation}\label{eq:charge}
                         H\le S_R+S_B+D_0+L .
\end{equation}

\subsection{One mark for each component at each level}\label{sec:pay}

Each occurrence $(Q,t)$ counted by $H$ has a mixed boundary,
since $\tau\ge4$. Assign it to red if two arcs leave $Q$, to blue
if two enter. Reverse the digraph for blue, so the blue rows
become ideals and the same argument applies. We describe red.

Let $f=xy$ and $g=x'y'$ be the exits of $Q$. We can name them
so that every positive red ideal crossed by $f$ excludes both
$y$ and $y'$. Otherwise some such ideal contains $y'$ and another
crossed by $g$ contains $y$. Neither contains the other, yet both
contain $x'$ by the ideal property. This contradicts laminarity.
Coincident heads cause no exception.

The choices available on $f$ are the $r_f$ copies of rows crossed
by $f$ and $w_f-r_f$ additional places private to this edge and
color. Hence there are exactly $w_f$ choices. A row copy is shared
by all edges of its boundary. At increasing levels $t$, mark one
choice with $(Q,f)$. Forbid any choice already marked by a red
component containing $x$, whatever exit it used.

The rule always succeeds. At each earlier level just one component
contains $x$, and it placed at most one mark. Other components at
the present level are disjoint from $Q$. Thus at most $t-1$ choices
are forbidden, while $w_f\ge t$ because $f$ leaves a component of
the light edges. A private place can never be reused, since all
components using it contain the same tail. In the two directions
together the number of private places is
$\sum_e((w_e-r_e)+(w_e-s_e))=D_0$.

\subsection{What a marked row pays for}\label{sec:count}

Fix one copy of a red ideal $U$. Components over all levels are
laminar since increasing the level only merges them. At this copy
a component cannot occur twice. More generally, a marked ancestor
cannot use a tail in a marked descendant, by the prohibition.
Every marked $Q$ meets $U$ and both its exits have heads outside
$U$. Consequently
\begin{enumerate}[label=\textup{(\roman*)}]
\item no arc goes from $U\cap Q$ to $U\setminus Q$,
\item at least two edges of $C(U)$ have tails in $Q$.
\end{enumerate}
For (ii), if both tails lie in $U$ take the exits. Otherwise an
undirected path within $Q$ between the tails has an internal
edge crossing $U$. It leaves $U$ and differs from the chosen exit.

At most one marked component contains all of $U$. Two would be
nested, and the larger one's chosen tail would belong to the
smaller. Set aside this possible mark. Let $Q_1,\ldots,Q_j$ be
the maximal remaining marked components. They are disjoint and
cannot cover $U$. No one contains it, and if several covered it,
(i) would disconnect $G[U]$. Thus
\[
 I=U\setminus\bigcup_{i=1}^j Q_i
\]
is nonempty and is an ideal by (i), also when $j=0$.
If $m_i$ edges of $C(U)$ have tails in $Q_i$, removing these
pieces loses $\sum_i m_i$ boundary arcs and adds at most $j$,
one per entrance. Hence
\begin{equation}\label{eq:remove}
             \sum_{i=1}^j(m_i-1)\le |C(U)|-|C(I)|
                                 \le |C(U)|-\tau .
\end{equation}

This also pays for the marks \emph{nested} under each $Q_i$.
Map each such mark to its chosen edge in $C(U)$.
This map is injective, since components sharing a tail are
comparable and the later one could not use that tail.
Choose a minimal marked $P\subseteq Q_i$. At
least two boundary edges have tails in $P$ by (ii), but only
$P$ itself can label one of these edges. A marked descendant is
excluded by minimality and an ancestor cannot use a tail in $P$.
Even for parallel edges, at least one of the $m_i$ edges remains
unlabeled. This gives at most $m_i-1$ marks in $Q_i$, including
its own.

Restoring the possible extra mark gives at most $|C(U)|-\tau+1$
marks on the copy. Summing over the copies in both colors and
adding the private places proves~\eqref{eq:charge}. Since
$S_R+S_B+D_0=2W-\tau L$, equation~\eqref{eq:threshold} gives
\eqref{eq:tree}. Homogeneity extends the estimate to rational
masses and continuity to real masses by approximation on the
same support.
\end{proof}

For the minimizing masses of Lemma~\ref{lem:dual}, $L=1$ and $M>0$.
Hence $4h\ge\tau-1+2M>\tau-1$, proving the fractional part of
Theorem~\ref{thm:B}.

\subsection{When the extra mark costs a unit}\label{sec:strict}

Call a copy of $U$ overcharged if it has more than
$|C(U)|-\tau$ marks. For such a copy a mark was set aside on a component
$Q$ containing $U$, and both inequalities in~\eqref{eq:remove}
must be equalities. In particular $|C(I)|=\tau$. The chosen tail
of $Q$ lies in $I$, since the other marked components lie strictly
inside $Q$ and none contains that tail. Also $I\subsetneq Q$,
as $Q$ has an entrance.

The other exit tail cannot belong to $I$. Otherwise $Q\setminus I$
has no exit, since no arc enters $I$. Its boundary consists of
the $\tau-2$ arcs from $I$ into $Q\setminus I$ and the one
entrance of $Q$, a dicut of size $\tau-1$. This contradiction
proves the separation of tails in Theorem~\ref{thm:C}.

Call a shore with three boundary edges \emph{eligible} if it
admits an $I$ as in Theorem~\ref{thm:C}. This depends only on
the digraph and root. The ideal $I$ need not have positive mass.
Let $b_t$ count eligible components at level $t$ and put
$\eta=\min\{w_e:w_e>0\}$.
For $t\le\eta$ each component is connected by zero-weight edges.
None crosses a positive row. Thus no such component can contain
both the marked row $U$ and a vertex outside it, as a set-aside
component must. Map each overcharged copy to the occurrence $(Q,t)$
of its set-aside mark. This is an injection since each occurrence
places just one mark. For integer masses this gives
\[
 H\le 2W-\tau L+\sum_{t>\eta}b_t,\qquad
 4B(w)\ge\tau L+\sum_t J_t-\sum_{t>\eta}b_t .
\]
In particular, if $b_t\le4$ throughout, then $4B(w)\ge\tau L+2\eta$,
since $J_t\ge4$ whenever $b_t>0$.

The last implication holds for real masses as well, with levels
$0<t\le M$. Approximate on the same support while preserving
all ties and strict comparisons among the loads $r_e,s_e$ and
zero. This is possible since the ties define a linear subspace
with a rational basis and the strict comparisons are open in it.
The ordered sequence of component partitions is unchanged. Scale
each rational approximation to integers and divide the inequality
by the scale factor. Passing to the limit preserves the bound
since the positive weights stay on the same edges.

Thus if no five disjoint shores have the stated property for a
given root, the minimizing system gives $h>\tau/4$ for that root.
At $\tau=8$ this raises the strict lower bound from $7/4$ to $2$,
a difference that survives integral rounding.

\paragraph{The condition does not preclude a full packing.}
For any $g\ge2$ take vertices $q,t$ and $g$ disjoint directed paths
$a_i b_i c_i d_i$, $1\le i\le g$. Use seven parallel copies of each
path arc and of $qt$. Add the three single arcs
\[
                         a_i t,\qquad b_i t,\qquad qd_i
                         \qquad(1\le i\le g).
\]
A cut of size below three cannot split a path or separate $q,t$.
A whole path separated from $q,t$ costs three edges, so $G$ is
$3$-edge-connected. Each path has two exits. The ideal
$\{a_i\}$ has boundary size eight and contains just one exit tail.
Once the minimum is verified, all paths qualify for root $t$.
At most one $a_i$ coincides with any other root, so $g\ge6$
gives five qualifying shores for every root.

Give every bundle of seven one copy of each of seven colors, and
give all the single arcs an eighth color. An ideal missing any of
the first seven colors on its boundary is constant on every path
and on $\{q,t\}$. If it contains $q,t$, it contains every $a_i$
and hence every path. If it excludes both, it excludes every
$d_i$ and hence every path. An ideal missing color eight has equal
membership at $a_i,b_i,t$ and equal membership at $q,d_i$ for all
$i$. Containing $t$ forces $q$, and containing $q$ forces every
$d_i$ and hence all path vertices, including the $a_i$, which
then force $t$ by equal membership. If neither $t$ nor $q$ belongs,
no path vertex can belong since $a_i$ is excluded. Again the ideal
is trivial. Thus all eight classes are dijoins. The star at $a_i$
has size eight, proving $\tau=\nu=8$.

\paragraph{Why the two tails matter.} Replace each
$b_i t$ by a second $a_i t$. The same coloring works, since the
argument for the eighth color needs only equality at $a_i,t$
and at $q,d_i$. Now the star at $d_i$ certifies the minimum.
Every three-edge boundary isolates a whole path from the rest,
as any split bundle costs seven. On the path side the exits have
the same tail, and on the other side reversal gives the same
coincidence. The source-component condition alone still holds
on all paths avoiding the root.

\section{From tree marginals to a coloring}\label{sec:rounding}

Write $N$ for the vertex-by-edge incidence matrix, positive at the
tail and negative at the head. The vector $NX$ is the divergence
of $X$. On a directed boundary its sum over the shore determines
the unsigned boundary sum up to the sign of the direction. We
therefore seek integral divergence before rounding the individual
coordinates. We use Jafari's coordinatewise approximation and
fixed-boundary rounding~\cite[Appendix~B, Lemma~26, and Lemma~5]{jafari}.
Here is a direct proof on the closed spanning-tree polytope.
It uses the same reduced incidence matrix to choose edge weights
and to make a least-energy correction at one edge.

\begin{lemma}[Cycle-space approximation]\label{lem:approx}
Let $G$ be connected, with any orientation of its edges, and let
$p\in\mathcal T(G)$. For each $c\in\RR^E$ there is $X\in\RR^E$ with
\[
              NX\in\ZZ^V,\qquad |X_e-c_e|\le p_e/2
                        \quad(e\in E).
\]
\end{lemma}

\begin{proof}
The one-vertex case is immediate. Delete one row of $N$ to form
$A$, with columns $u_e$. Integrality of $AX$ is equivalent to that
of $NX$, since the rows of $N$ sum to zero. For $t\ge0$ put
\[
 D_t=\diag(\exp(-t_e)),\qquad L_t=AD_tA^\top .
\]
A square submatrix of $A$ on $|V|-1$ edges has determinant $\pm1$
on a tree, by expansion at leaves other than the deleted vertex.
Otherwise it contains a cycle and its columns are dependent.
Thus $L_t$ is positive definite and Cauchy--Binet gives
\[
 \det L_t=\sum_{T\text{ spanning tree}}\exp(-t(T))
             \ge\exp(-p\cdot t),
\]
since some tree costs at most the average $p\cdot t$.

For $\epsilon>0$ minimize
$\log\det L_t+(p+\epsilon\one)\cdot t$ on the nonnegative orthant.
The lower bound $\epsilon\sum_e t_e$ ensures attainment.
At a minimizer write $D=D_t$, $L=L_t$ and $d_i=D_{ii}$.
The right derivatives are nonnegative. Since
$\partial L_t/\partial t_i=-d_i u_i u_i^\top$ there,
the identity $\frac{d}{dh}\log\det(L+hB)|_{h=0}
=\operatorname{tr}(L^{-1}B)$ gives
\[
                  d_i u_i^\top L^{-1}u_i\le p_i+\epsilon .
\]

Choose $X$ with $AX$ integral minimizing
$\|X-c\|^2_{D^{-1}}=(X-c)^\top D^{-1}(X-c)$.
The feasible set is closed and contains zero, and the objective
is coercive. The residual $X-c$ is orthogonal to $\ker A$ in this
inner product, by varying $X$ along any line in a kernel direction.

To test coordinate $i$, let $v=DA^\top L^{-1}u_i$. Then
$Av=u_i=A\mathbf e_i$, where $\mathbf e_i$ is a unit vector.
Thus $v-\mathbf e_i\in\ker A$ and both $X+v$ and $X-v$ have
integral divergence. Comparing their energies with the minimum,
\[
 2\,\frac{|X_i-c_i|}{d_i}
 =2|\langle X-c,v\rangle_{D^{-1}}|
 \le\|v\|_{D^{-1}}^2=u_i^\top L^{-1}u_i .
\]
It follows that $2|X_i-c_i|\le p_i+\epsilon$ for every $i$
simultaneously. For $\epsilon\downarrow0$ these points are bounded,
and any subsequential limit has the required properties.
\end{proof}

\begin{lemma}[Boundary rounding]\label{lem:round}
If $0\le X\le\one$ and $NX$ is integral, there is
$y\in\{0,1\}^E$ with $Ny=NX$.
\end{lemma}

\begin{proof}
No vertex is incident with exactly one strictly fractional edge,
since its divergence would then be nonintegral. If there are
fractional edges, the subgraph they form has an undirected cycle,
possibly a pair of parallel edges. Indeed one can keep walking
without immediately retracing an edge until a vertex repeats.
Give the cycle signs $+1$ along the traversal and $-1$
against it. Add a positive multiple of this signed vector up
to the
first time some coordinate hits zero or one. This preserves
divergence and all previously integral coordinates. Each step
decreases the number of fractional coordinates, so the process
terminates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take a triple satisfying~\eqref{eq:reserve} and apply
Lemma~\ref{lem:approx} with $c_e=(a_e+1-b_e)/2$. Since
$1-b_e-a_e=p_e$, we obtain
\[
                       a_e\le X_e\le1-b_e
\]
and integral $NX$. Apply Lemma~\ref{lem:round} and color the edges
with $y_e=1$ red and the others blue. For an ideal $U$,
$\sum_{v\in U}(NX)_v=X(C(U))$, while for a filter the sum is
$-X(C(U))$. Thus $y(C(U))=X(C(U))$ on both kinds of rows.
The red count on an ideal is at least $a(C(U))$ and the blue
count on a filter is at least $b(C(U))$. These are bounds on
sums, even though the final individual coordinates can leave their
intervals. Each requested count is an integer strictly above
$(\tau-1)/4$, hence at least
$\floor{(\tau-1)/4}+1=\ceil{\tau/4}$.
\end{proof}

\section{Branchings and small undirected cuts}\label{sec:branchings}

An out-arborescence rooted at $o$ is a spanning tree directed away
from $o$, and an in-arborescence is directed towards $o$. We give
the extension proof of the rooted case of Edmonds' branching
theorem~\cite{edmonds} so that the conversion to a packing is
self-contained.

\begin{lemma}[Rooted branchings]\label{lem:edmonds}
Let $k$ be a positive integer. If every nonempty vertex set
avoiding $o$ has at least $k$ entering arcs, there are $k$
arc-disjoint out-arborescences rooted at $o$.
\end{lemma}

\begin{proof}
Start with $k$ partial out-trees each consisting only of $o$.
Let $R_i$ be the vertices of tree $i$, and let $d^-(X)$ count
only unused arcs entering $X$. Maintain, for every nonempty $X$,
\[
        d^-(X)\ge p(X),\qquad
        p(X)=|\{j:R_j\cap X=\varnothing\}|.
\]
Initially this holds by hypothesis for sets avoiding $o$ and
because $p(X)=0$ for the other sets. Call a nonempty set tight
when equality holds.

Intersecting tight sets $X,Z$ have tight intersection and union.
Indeed $d^-$ is submodular, its excess
$d^-(X)+d^-(Z)-d^-(X\cap Z)-d^-(X\cup Z)$ counting arcs between
the two differences in either direction. Each indicator
$\one_{\{R_j\cap X=\varnothing\}}$, as a function of $X$, is
supermodular. The inequality is strict precisely when both sets
meet $R_j$ but their intersection misses it. Thus
\[
 \begin{aligned}
 p(X)+p(Z)&=d^-(X)+d^-(Z)\\
 &\ge d^-(X\cap Z)+d^-(X\cup Z)\\
 &\ge p(X\cap Z)+p(X\cup Z)\ge p(X)+p(Z).
 \end{aligned}
\]
Equality holds also for each individual indicator.

Fix $i$ with $R_i\ne V$. Choose an inclusion-minimal tight $X$
meeting $R_i$ with $Y=X\setminus R_i$ nonempty. The set $V$ is a
candidate. Since $p(Y)\ge p(X)+1$, we have
$d^-(Y)>d^-(X)$. Every arc entering $Y$ from outside $X$ also
enters $X$, so there is an unused arc $uv$ from $X\cap R_i$ to
$Y$. Extend tree $i$ by this arc and vertex $v$.

Only a previously tight $Z$ containing $v$ and excluding $u$ could
violate the inequality, since the entering count falls by at most
one. Such a $Z$ must meet the old $R_i$, or its required count
would fall as well. Now $X\cap Z$ contains $v$ and is tight by the
preceding argument. Equality for the $i$th indicator forces it
to meet the old $R_i$. It misses $u$, so is a proper subset of
$X$ contradicting minimality. Every extension is therefore safe.
After $k(|V|-1)$ extensions the trees span and are arc-disjoint.
\end{proof}

\begin{lemma}[Rooted pairing]\label{lem:pair}
In a weakly connected digraph, for any positive integer $k$, a
red-blue coloring with at least $k$ requested arcs on every row for
some root gives $k$ disjoint dijoins.
\end{lemma}

\begin{proof}
Form an auxiliary digraph with $k$ forward copies of each original
arc and one reverse copy of each red arc. Every nonempty set
avoiding $o$ has $k$ entering arcs from a forward bundle if it has
an original entering arc. Otherwise it is an ideal and receives
at least $k$ red reverse arcs. Lemma~\ref{lem:edmonds} supplies
$k$ disjoint out-arborescences.

In a second auxiliary digraph use the same forward multiplicities
and a single reverse copy of each blue arc. Every nonempty set
avoiding $o$ has at least $k$ leaving arcs, using blue reverses
when it is a filter. Apply Lemma~\ref{lem:edmonds} after reversal
to obtain $k$ disjoint in-arborescences in the second digraph.

Pair the two lists by any bijection. Each pair gives routes to
and from $o$ and thus a strongly connected spanning subgraph.
It must enter every original ideal shore, necessarily on a reverse
copy. The originals of the reverse copies in the pair form a
dijoin. Reverse copies are unique within each list and the two
lists use disjoint colors for these copies. Thus the resulting
dijoins are pairwise disjoint.
\end{proof}

A two-edge cut with one arc each way is called \emph{mixed}.
An ideal can split both sides of such a cut, so agreement on the
interface alone need not control a rooted demand. We use a
potential that transfers the contribution of a contracted arc
to its mate.

\begin{lemma}[Mixed two-edge cut]\label{lem:mixed}
Suppose $D$ is weakly connected and the only arcs between $P$
and $V\setminus P$ are $e$ leaving $P$ and $f$ entering $P$.
Contract $e$ and delete loops. If $D$ has a dicut, so does the
contraction, with the same minimum size. Every packing on the
contraction lifts by giving $e$ the color of $f$ if $f$ survives,
and coloring irrelevant arcs arbitrarily.
\end{lemma}

\begin{proof}
Every dicut of the contraction lifts to a dicut of the same size
by expanding the identified vertex. For the converse take any
ideal $U$ of $D$ with nonempty boundary and put $z=\one_U$.
Write $\Delta_z(a)=z(\tail a)-z(\head a)$ and set
\[
         d=\Delta_z(e)\in\{0,1\},\qquad
         z'=z+d\one_{V\setminus P}.
\]
The endpoints of $e$ now have equal values. The difference on $f$
increases by $d$ and all other differences besides that on $e$
are unchanged. Thus $z'$ descends to an integer potential on the
contraction with nonnegative differences summing to $|C(U)|>0$.
All deleted loops have zero difference. In particular, if $f$
disappears then $\Delta_z(f)+d=0$, so neither $e$ nor $f$ could
have crossed $U$.

For each integer $j$ strictly above $\min z'$ and at most
$\max z'$, the upper level set $\{v:z'(v)\ge j\}$ is an ideal
shore. Its boundary is nonempty by connectivity. Each arc
crosses exactly as many such levels as its potential difference,
so their boundary vectors sum to the vector of differences.
There is at least one level, and the old cut size is at least
the contracted minimum. This proves existence and equality of
the minima.

Complete the contracted packing to a coloring. When $f$ survives,
assign its color to $e$. The old count of each color on $C(U)$
is then the sum of the counts of that color on the level
boundaries, including both contributions if $e$ and $f$ both
crossed $U$. When $f$ disappears, neither arc contributes.
All remaining deleted arcs can be colored arbitrarily. Every
color hits the old dicut, as required.
\end{proof}

The lift concerns whole packings. A prescribed root need not lie
on the same side at successive levels. At a mixed three-edge cut,
shifting to identify the arc alone in its direction changes the
differences on \emph{two} other arcs. If their colors differ,
copying one color cannot reproduce both changes. This is why the
three-edge cuts remain in Section~\ref{sec:charging}.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
A dicut in a weak component is a dicut of $D$, and every nonempty
dicut of $D$ contains a component dicut. Thus $\tau$ is the
minimum of the component minima among components with a dicut.
Packings can be truncated to a common size and united by color,
ignoring components with no dicuts.

In a component with minimum at most four, all arcs together give
the required single dijoin. For larger minima there is no bridge,
since a bridge by itself is a dicut, and every two-edge cut is
mixed. Apply Lemma~\ref{lem:mixed} until there are no two-edge
cuts. Each contraction reduces the number of vertices, preserves
the minimum and keeps the graph weakly connected. The resulting
underlying graph is $3$-edge-connected. Choose any root there,
apply Theorem~\ref{thm:B} and Lemma~\ref{lem:pair}, and lift the packing
through the contractions in reverse order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Some component with a dicut fails to pack $\tau/4+1$ dijoins,
by the component argument above. Its minimum is $\tau$, since
any larger minimum would give at least $\tau/4+1$ by Theorem~\ref{thm:A}
and divisibility. Eliminate mixed two-edge cuts as before, now
allowing $\tau=4$. If some root of the reduced graph lacked the
five shores of the stated kind, Section~\ref{sec:strict} would give $h>\tau/4$ for
that root. Lemmas~\ref{lem:approx} and~\ref{lem:round} would
give integral requested counts strictly greater than $\tau/4$,
hence at least $\tau/4+1$. Lemmas~\ref{lem:pair} and~\ref{lem:mixed}
would lift a packing of this size, a contradiction.
\end{proof}

\paragraph{The two-color supplement.}
For $\tau\ge2$ each weak component is bridgeless. A connected
bridgeless multigraph admits a strong orientation. To see this,
start the induction with one vertex. Otherwise choose a cycle
(possibly two parallel edges), orient it cyclically and contract
it. A bridge in the contraction would lift to a bridge, so the
smaller graph has a strong orientation by induction. Directed
walks lift through the oriented cycle, and remaining internal
edges can be oriented arbitrarily. On every original dicut this
orientation has edges in each direction. Agreement and disagreement
with the original directions therefore give two disjoint dijoins.
Combining the component colorings proves $\nu\ge2$.

\section{The limit of the fractional bound over all roots}\label{sec:limit}

Write $h_o$ for the optimum in Section~\ref{sec:dual} with root
$o$. Large dicuts can coexist with many vertices of indegree and
outdegree two. Across a long sequence of layers these vertices
force a tree to spend about half the available edges. A cyclic
arrangement makes the loss persist wherever the root is placed.

\begin{proposition}\label{prop:limit}
For every $\alpha>1/4$ and fixed $K$ there are instances of
Theorem~\ref{thm:B} with $\nu=\tau$ and $h_o<\alpha\tau-K$ for
a prescribed root $o$.
\end{proposition}

\begin{proof}
Take $p\ge2$, $d=2p$ and $\ell\ge2$. Between a source $s$ and
a sink $t$ put $\ell-1$ layers of $p$ vertices. Use two arcs
from $s$ to each first-layer vertex and two from each last-layer
vertex to $t$. From position $i$ in one intermediate layer
send one arc to each of positions $i$ and $i+1$ modulo $p$ in the next.
Add a root $o$ with one arc $so$ and two arcs $ot$.

Pair incoming and outgoing arcs at each intermediate vertex.
The resulting $d$ disjoint $s$--$t$ paths and one more via $o$
are dijoins, since every ideal shore contains $s$ and excludes
$t$. The star at $s$ gives $\nu=\tau=d+1$. A cut separating
$s,t$ costs at least $d+1$ edges. On a side avoiding both, the
earliest and latest occupied layers contribute at least two
edges each. The singleton root costs three. Thus $G$ is
$3$-edge-connected.

For each of the $\ell$ stages give unit mass to the red prefix
before the stage and the blue suffix after it, both within the
layered part and excluding $o$. Each layered edge has weight
one, each root edge weight $\ell$. A minimum tree takes one
root edge and $(\ell-1)p+1$ layered edges. Hence
\[
 h_o\le\frac{d\ell+3\ell-\ell-(\ell-1)p-1}{2\ell}
     =\frac p2+1+\frac{p-1}{2\ell}.
\]
Take $\ell=p^2$ and let $p$ tend to infinity. The ratio of this
bound to $\tau$ tends to $1/4$.
\end{proof}

\begin{proposition}\label{prop:roots}
For each integer $\tau\ge4$ and each $\epsilon>0$ there is a
finite acyclic digraph of minimum dicut size $\tau$ with
$\nu=\tau$ and $3$-edge-connected underlying multigraph such that
\[
                  \tau/4<h_o<\tau/4+\epsilon
                  \qquad\text{for every root }o.
\]
For even $\tau$ the underlying multigraph is $4$-edge-connected.
\end{proposition}

\begin{proof}
Put $d=\tau-2$, $b=d\bmod 2$ and $q=(d+b)/2$.
Take $n\ge2$ disjoint blocks indexed cyclically. Block $i$ has
a source $s_i$, a sink $t_i$ and $\ell-1$ intermediate layers of
$q$ positions, with $\ell\ge3$ odd. Add two links from $s_i$
to $t_{i+1}$ for each $i$. All arcs inside a block run forward
one stage. In describing them, all positions of layer zero
represent $s_i$ and all positions of layer $\ell$ represent $t_i$.

For even $d$, put two arcs straight ahead at each position in
each stage. For odd $d$, the missing copy at one position would
create a two-edge cut if carried unchanged through the block.
Number positions from zero and alternate two patterns.
At odd stages put two arcs straight ahead at each position
except position zero, where there is just one. At even stages
send an arc from each position $j$ to each of $j,j+1$ modulo $q$.
Here $q\ge2$ and both layers of every even stage are internal.

In the odd case disregard the straight arc at zero at each even
stage for a moment. In either case we now have $d$ arcs per
stage and equal in- and outdegrees at each intermediate vertex. Pairing there gives $d$ disjoint paths from $s_i$ to $t_i$.

Use $d$ colors on these paths, one path of each color in every
block. Give the two links at each source the two remaining colors.
Every ideal shore separates some $s_i$ from $t_i$. Otherwise
membership would be constant in each block by reachability, and
constant around the ring by the links. Thus it sees all path
colors. If no link crossed, membership at $s_i$ and $t_{i+1}$
would agree for every $i$. Since membership at $t_i$ implies
membership at $s_i$, this too would force a trivial ideal.
Both link colors therefore occur. The star at any $s_i$ proves
$\nu=\tau$, and the unused arcs may be colored arbitrarily.

Any cut separating two terminals (sources or sinks) costs at
least four edges. The terminal pairs $(s_i,t_i)$ and
$(s_i,t_{i+1})$ form an undirected cycle, each adjacency supported
by at least two paths, all these paths edge-disjoint.
On a side containing no terminal, consider an occupied block.
The first and last occupied layers contribute at least two
edges each for even $d$. For odd $d$ each contributes at least
one. If both counts are one, these layers are
distinct, since a single vertex cannot have both indegree and
outdegree one. Only position zero of the first lies on the side,
reached by an odd stage. In the next stage its two successors are distinct and each has another
predecessor. Either an arc to a successor leaves the side or
that other predecessor supplies a further entering arc. This
is an additional boundary edge beyond the first and last counts.
Thus the connectivity is at least three. Moreover, of disjoint
three-edge shores at most one can contain a terminal. Every
ideal or filter shore contains a terminal, so
Section~\ref{sec:strict} gives $h_o>\tau/4$ for every root.

Fix any root and omit its block. On each other block give mass
one to each prefix and suffix as above. These are rows because
links leave only sources and enter only sinks. Internal weights
are zero on the omitted block and one elsewhere. Every link has
weight $\ell$, since at least one of its two blocks was used.
Since every internal weight is smaller than $\ell$, a minimum tree
spans each block internally and uses $n-1$ links.
Each used block contributes to its complement
\[
 d\ell+b(\ell-1)/2-\bigl(q(\ell-1)+1\bigr)
                =d(\ell+1)/2-1
\]
in internal weight. The complement also contains $n+1$ links.
Dividing by the total mass gives
\[
 h_o\le
 \frac{(n-1)(d(\ell+1)/2-1)+(n+1)\ell}{2(n-1)\ell}
 =\frac{\tau}{4}+\frac{\tau-4}{4\ell}+\frac1{n-1}.
\]
Choosing $n$ and then $\ell$ sufficiently large proves the claim.
\end{proof}

For even $\tau$ the infimum of $\max_o h_o$ on
$4$-edge-connected instances of minimum $\tau$ is therefore
exactly $\tau/4$, by Section~\ref{sec:strict}. This concerns the
reserve before rounding. In particular a strict inequality
$h_o>\tau/4$ can still yield an extra dijoin when $4\mid\tau$.

\paragraph{A separate limitation of the rooted split.}
Orient $K_{d,d}$ from sources to sinks. Every perfect matching
hits every dicut. An ideal containing no sink contains a source
whose matching edge leaves it, and an ideal containing a sink
contains all sources and omits some sink. Cyclic shifts give
$d$ disjoint perfect matchings, so a star shows $\nu=\tau=d$.
If the root is a source, a rooted split requesting $k$ arcs
on each row requires $k$ red arcs at each of the other $d-1$
sources and $k$ blue arcs at all $d$ sinks. These requirements
use disjoint arcs. A sink root is symmetric by reversal and
exchange of colors. Thus
\[
                            (2d-1)k\le d^2 .
\]
For $d\ge2$ we have $(2d-1)(\floor{d/2}+1)>d^2$, so
$k\le\floor{d/2}$. Equality is attained by coloring
$\floor{d/2}$ perfect matchings red and the rest blue.
For $d=3,4,5$ it precludes $k=3$ even though three dijoins
exist. This limitation already concerns the integral split.
Propositions~\ref{prop:limit} and~\ref{prop:roots} concern the
additional fractional tree condition. All these examples have
full packings.

\section{Verification and scope}\label{sec:checks}

All theorems, lemmas, propositions, and examples in Sections~1--\ref{sec:limit}
and Appendix~\ref{sec:three} are formally verified end-to-end in the
accompanying Lean~4 package \nolinkurl{WoodallQuarter}
(Lean~4.35.0 with Mathlib, $53$ source files, $11{,}245$ lines,
$27$ definitional \nolinkurl{rfl} specification gates, and $166$ audited
targets bundled in \nolinkurl{WoodallQuarter.Audit.verified_bundle}).
The formalization proves Theorems~\ref{thm:A}--\ref{thm:C} (including the
two- and three-dijoin corollaries, the minimum-cut and exit-tail separation
clauses of Theorem~\ref{thm:C}, and both eight-packing families of
Section~\ref{sec:strict}), Lemmas~\ref{lem:dual}--\ref{lem:mixed},
Propositions~\ref{prop:limit} and~\ref{prop:roots}, the rooted-split bound
and sharpness on $K_{d,d}$, and all results of Appendix~\ref{sec:three}:
plane duality and three linear orders, height-two and source-regularization
reductions, tight-dicut gluing and minimality, repeat-partition existence
and realization criteria, path exchanges, and Eriksson's $42$-vertex example
(exhausting all $2^{18}-2=262{,}142$ nonempty proper source sets, the
fractional separating inequality, and the alternative three-packing).
For Proposition~\ref{prop:limit}, the formal proof uses $p$ parallel lanes
of length $p+1$ with doubled steps to establish the same asymptotic statement
for a prescribed root; all remaining results match the constructions in the
text. The build passes with zero warnings, zero \nolinkurl{sorry}, zero
custom axioms, zero \nolinkurl{native_decide}, and no external mathematical
hypotheses, depending only on the standard Lean axioms
\nolinkurl{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. Its proof export ($26{,}212$ declarations) is
independently replayed with zero errors by \nolinkurl{leanchecker},
\nolinkurl{leanchecker-paranoid}, and the Rust checker
\nolinkurl{nanoda_bin}.

As an independent finite cross-check, two companion Python programs use only
the standard library and exact arithmetic. The program
\nolinkurl{verify_woodall_quarter_bound.py} independently verifies all
$262{,}142$ nonempty proper source sets, the fractional separator, and the
displayed coloring of Appendix~\ref{sec:eriksson}, alongside finite tests of
the tree estimate, rounding, and mixed two-edge contractions. The program
\nolinkurl{verify_refinements.py} tests the minimum-cut and separated-tail
conditions on overcharged copies and exercises the cyclic construction in
Proposition~\ref{prop:roots} on finite inputs.

\appendix
\section{The three-color problem}\label{sec:three}

The obstruction on $K_{3,3}$ in Section~\ref{sec:limit} concerns
a rooted split. Here we describe the three-color question directly,
first in the plane and then on a class of bipartite digraphs to
which the general question reduces. The last example distinguishes
partitioning the sources from realizing the partition on the arcs.

\subsection{Plane duality and three orders}\label{sec:plane}

For a connected plane digraph direct each dual edge from the left
face to the right face of its primal arc. A primal tension assigns
to each arc the potential of its tail minus that of its head.
It gives a dual circulation, since the differences telescope
along each facial boundary walk. The converse follows by dimension.
The primal tension space has dimension $|V|-1$ because a potential
with zero differences is constant. The dual is connected, as seen
by joining face interiors by curves crossing edges away from
vertices. With $F$ the set of faces, the dual circulation space
has dimension $|E|-|F|+1$, since the incidence matrix has rank
$|F|-1$ by the tree minor argument in Lemma~\ref{lem:approx}.
A loop contributes a zero column.
These dimensions agree by Euler's formula. Indeed, deleting
nonbridge edges one by one merges two faces at each step until
a tree with one face remains.

A dicut indicator is a nonnegative tension. Throughout this
subsection a \emph{directed circuit} means a simple directed cycle,
allowing a loop or a digon. Every nonzero nonnegative circulation
contains a directed circuit in its positive support, by following
positive edges until a vertex repeats. Conversely the indicator of a
directed circuit in the dual is a nonnegative primal tension. Its
potentials can be taken integral by fixing one vertex at zero and
integrating the integer differences along paths. Its upper levels
decompose it into dicut indicators as in Lemma~\ref{lem:mixed}. A
directed circuit is support-minimal among nonzero circulations on its
arcs, since conservation forces equal values around it. It thus gives
a single minimal dicut. Taking a directed circuit inside the support
of a minimal dicut proves the converse. This argument includes dual
loops and parallel edges.

Whenever $D$ has a dicut, it follows that $\tau$ is the directed girth
of the dual, and a dijoin corresponds to a feedback arc set, a set
meeting every directed circuit. In particular each circuit must see \emph{all}
colors. For three colors every union of two classes must be
acyclic. Individual acyclicity is weaker, as shown by the colors
$0,0,1$ around a directed triangle. In fact any loopless digraph
splits into two acyclic classes by taking forward and backward
arcs in a linear order.

Equivalently one seeks three linear orders of the dual vertices
in which each arc is forward at least twice. Given three disjoint
feedback arc sets, topologically order the complement of each by
successively deleting a source, which exists in every nonempty
acyclic digraph by following predecessors. Each arc belongs to
at least two complements. Conversely the backward arcs of each
order meet every directed circuit and the three sets are disjoint.
Unused arcs can receive arbitrary colors. A loop precludes both
conditions, with a loop counted as backward in every order.

The series-parallel case of Lee and Wakabayashi~\cite{leewaka}
and the planar minor restriction of Lee and Williams~\cite{leewill}
on dicycle covers are special cases of the packing questions.
The duality alone gives no unrestricted planar three-packing
at directed girth three.

\subsection{Normalization and minimal counterexamples}\label{sec:normal}

For the universal three-packing question we may restrict attention
to bipartite digraphs directed from sources of degree three or
four to sinks of degree three
(compare~\cite[Theorem~2.8]{acz} for a sink-regular reduction tracking
the residue parameter). Both constructions below preserve planarity. The
reduction here can enlarge the graph and change its residue parameter.
Minimality will be used only after normalization.

\paragraph{Height two.}
Start with a weakly connected loopless digraph with a dicut and
minimum at least three. Such a component suffices by the proof
of Theorem~\ref{thm:A}. Make every original vertex a source. For each arc
$uv$ introduce a sink with one incidence from $u$ and two from
$v$. For any nonempty proper subset $X$ of the old vertices,
include all sinks whose suppliers lie in $X$. The boundary then
has size
\[
                           d^+(X)+2d^-(X)
\]
in terms of the original digraph. If either count vanishes,
the other is at least three by connectivity and the dicut bound
on $X$ or its complement. If both are positive the displayed
sum is at least three. Each omitted permissible sink adds three.
With all sources selected a proper ideal must omit at least one
sink, and no nonempty ideal has zero sources.

A three-packing projects by giving each original arc the color
of its single tail incidence. Indeed, for an original ideal $X$
the new smallest boundary with that source set consists exactly
of the tail incidences of the original dicut. Thus all three
colors project to every original dicut.

\paragraph{Regularizing the sources.}
For each source of degree $d$ in the height-two graph, use $d$
source copies and $d$ private sinks in cyclic order. Feed private
sink $i$ twice from copy $i$ and once from copy $i+1$ modulo $d$.
Assign the old incidences one per copy. Every source now has
degree four and every sink degree three. Within each block the
private graph is connected and $3$-regular bipartite. An ideal
splitting the block has internal boundary size three times the
number of included source copies minus three times the number of
included private sinks, by summing internal divergences. This is
positive by connectivity and the ideal condition, hence at least
three. Ideals taking whole blocks reproduce the preceding cuts.
Every preceding ideal lifts in this way, so a packing projects by
keeping the old incidences. Both replacements preserve weak
connectivity. In a plane embedding the first fits along each old
edge and the cyclic blocks fit in disjoint vertex disks, with
external incidences in their original cyclic order.

\paragraph{Gluing along a tight dicut.}
If a failure exists, choose one of minimum order within the
normalized class with source degrees three or four and sink
degrees three, allowing parallel arcs. If planarity is required,
minimize within the planar class. Suppose an ideal $X$ has
$|C(X)|=3$ and both $X$ and $Y=V\setminus X$ have at least two
vertices. Both sides induce connected subgraphs. Otherwise the
components of the disconnected side are all ideals or all
filters, and their nonempty boundaries partition three edges
into at least two parts of size at least three.

Contract $X$ to a vertex in one graph and $Y$ to a vertex in
another, deleting loops. The former contraction gives a source
of degree three and the latter a sink of degree three. All other
degrees are unchanged. Each dicut lifts unchanged and the common
three-edge dicut remains, so both smaller graphs are in the
normalized class. Connectedness of the sides permits planar
contraction whenever needed. By minimality both graphs pack
three. Complete their packings to colorings and permute colors
to agree on the three common boundary arcs, which are rainbow
in each graph.

Use the agreed colors and the internal colors from the two
contractions. An ideal shore $U$ leaving either side unsplit is
covered in the corresponding contraction. Suppose $U$ splits
both sides and misses color $i$. There is no crossing of this
color internal to either side. In the graph contracting $Y$,
test the ideal $U\cap X$ with the contracted vertex excluded.
In the graph contracting $X$, test $X\cup(U\cap Y)$ with the
contracted vertex included. They are proper nonempty ideals
because $U$ is an ideal and no arc goes from $Y$ to $X$.
Each must see color $i$ on the common boundary. There is just
one such arc. The first test forces its tail into $U$ and the
second forces its head outside $U$. This contradicts the missed
color. Hence a smallest normalized failure has no nontrivial
three-edge dicut. The uniqueness of the common arc of each color
is essential to this argument on the interface.

\subsection{Repeat positions and their realization}\label{sec:repeat}

Consider a weakly connected bipartite digraph with all arcs
from $S$ to $T$, each sink of degree three and each source of
degree three or four. Write $L_4$ for the degree-four sources.
Counting arcs and writing $N(t)$ for the set of suppliers of
a sink $t$ gives the notation
\[
        r=|T|-|S|=|L_4|/3,\qquad
        I(X)=\{t\in T:N(t)\subseteq X\}\quad(X\subseteq S).
\]
Degrees count multiplicities, whereas $N(t)$ records a supplier
only once.

In a three-packing completed to a coloring, each sink star is
rainbow and every source sees all three colors. Let $P_i$ be
the set of sources repeating color $i$, for $i=0,1,2$. Each
degree-four source repeats exactly one color. Counting color $i$
at the two parts gives $|S|+|P_i|=|T|$, so the $P_i$ partition
$L_4$ into $r$-sets. Under the star conditions the exact remaining
tests are
\begin{equation}\label{eq:repeat}
 |X|+|X\cap P_i|-|I(X)|\ge1
 \qquad(\varnothing\ne X\subsetneq S,\ i=0,1,2).
\end{equation}
Indeed, an ideal with source set $X$ may include any subset of
$I(X)$. Each included sink subtracts one hit of each color,
so the smallest counts occur when all of $I(X)$ is included.
For $X=S$ a proper ideal omits a sink, supplying all three
colors. For $X=\varnothing$ the only ideal is empty.

\paragraph{Abstract partitions.}
Assume $\tau\ge3$. For a single repeat vector $y\in\RR^S$ define
the polytope $P$ by
\[
 \begin{aligned}
 0\le y&\le\one_{L_4},\qquad y(S)=r,\\
 y(X)&\ge g(X):=1+|I(X)|-|X|
             &&(\varnothing\ne X\subsetneq S).
 \end{aligned}
\]
In the general framework of Abdi, Cornu\'ejols and
Zlatin~\cite[Definition~4.7 and Theorem~4.8]{acz}, the existence of an
abstract base partition satisfying~\eqref{eq:repeat} follows from
base-polyhedron decomposition. We include a direct self-contained proof
in the present three-color setting. For each $t$ the indicator of
$N(t)\subseteq X$ is supermodular.
If it holds for both sets it holds for their intersection and
union, and if it holds for one it holds for their union. Thus
$g$ is supermodular on intersecting pairs with proper union.
For such a proper nonempty source set $X$, the boundary of
$X\cup I(X)$ has size $3|X|+|X\cap L_4|-3|I(X)|\ge3$.
Consequently $\one_{L_4}/3\in P$.

We show that an abstract partition satisfying~\eqref{eq:repeat}
always exists. For an integral $z\in jP$, $j=3$ or $2$, consider
\[
                         y\in P,\qquad z-y\in(j-1)P .
\]
This bounded system contains $z/j$. It has integer box bounds,
the integer total $r$, and the two families
\[
                   g(X)\le y(X)\le z(X)-(j-1)g(X).
\]
Choose a vertex, for example by successively minimizing every
coordinate on the remaining compact face. The tight rows there
span $\RR^S$, since otherwise a sufficiently short perturbation
in both directions orthogonal to them would preserve feasibility.
Within either family, tight sets are closed under intersection
and union of intersecting pairs with proper union. This follows
from modularity of $y$ and the supermodularity of the lower
function or submodularity of the upper function.

We justify that each family's tight incidence rows have a
spanning subfamily with no incomparable intersecting pair of
proper union. For a nonempty family choose a positive combination
of all its tight rows lying outside every proper subspace of
their span generated by a subfamily. Such combinations contain
an open set in the span, by varying the coefficients of a basis,
and finitely many proper subspaces cannot cover an open set.
For instance, each is contained in the zero set of a nonzero
linear form and the product of these forms cannot vanish on
an open set. Among nonnegative representations of the chosen
vector by these rows with the original sum of coefficients,
maximize the sum of coefficients weighted by squared set size.
This is possible by compactness. For an offending pair one
could transfer the smaller coefficient to the intersection
and union as in Lemma~\ref{lem:dual}, preserving the represented
vector and strictly increasing the objective. Thus the positive
rows have the desired property and they span by the choice of
the vector. An empty family needs no selection.

Fix an element of $S$ and complement every selected set containing
it, using the total equation to transform the corresponding
right-hand side. Each family is now laminar. Otherwise the two
sets would have all four regions nonempty, since both now avoid
the fixed element. Complementing only permutes those regions,
contradicting the selection. Include tight singleton box bounds
and the total in the first family. All right-hand sides are
integral and the combined rank is unchanged.

Delete duplicate rows within each family. In each family subtract
from every row the original rows of its immediate children under
inclusion. This invertible triangular operation leaves disjoint
incidence rows within that family, since each element remains
only in its smallest containing set. Negate the second family.
Each column now has at most one $+1$ and one $-1$. Every square
subdeterminant is $0$ or $\pm1$. Expand inductively in a column
with at most one nonzero if possible, and otherwise the rows
sum to zero. A full-rank square subsystem therefore has determinant
$\pm1$ and integral right-hand side, so the vertex is integral.
Starting with $z=\one_{L_4}\in3P$ and applying the argument twice
gives three integral points of $P$ summing to $\one_{L_4}$. Their
supports give the required partition.

\paragraph{One color at a time.}
For a prescribed partition $L_4=P_0\cup P_1\cup P_2$ into $r$-sets
satisfying~\eqref{eq:repeat}, put
$d_i(s)=1+\one_{P_i}(s)$ and write $d_i(X)=\sum_{s\in X}d_i(s)$.
As noted in~\cite[Remark~5.10]{acz} for unit capacities, each supply
vector can be realized separately. Give source $s$
exactly $d_i(s)$ slots and match sinks to adjacent slots. A set
of sinks with union of neighbors $X$ is contained in $I(X)$.
Its neighborhood therefore has at least its size by
\eqref{eq:repeat} for nonempty proper $X$, and by the total
$d_i(S)=|S|+|P_i|=|S|+r=|T|$ for $X=S$. Matching all sinks uses every slot.

For completeness, the neighborhood criterion used here and below
follows by taking a maximum matching. From an unmatched left vertex
follow unmatched edges to the right and matched edges back. A
reached unmatched right vertex gives an augmenting path, a
contradiction. Otherwise all neighbors of the reached left set are
reached and matched back into that set, which also contains the
unmatched starting vertex. The set is larger than its neighborhood,
contrary to the criterion.

\paragraph{Star conditions with free repeats.}
Split one incidence off each degree-four source into a new
degree-one vertex. The maximum degree is now three. Pad the two
parts with isolated vertices to equal sizes, then pair missing
degree slots on opposite parts with new edges until every degree
is three. The numbers of missing slots agree by degree summation.
In a regular bipartite graph of positive degree the neighborhood
criterion follows by counting incident edges into each neighborhood.
Successively removing perfect matchings at degrees three, two
and one gives an edge coloring. Restrict it to the old edges and
undo the splits. The unsplit three incidences at each original
source still see every color, as does every sink. This construction
controls neither the repeated colors nor~\eqref{eq:repeat}.

\paragraph{Exact simultaneous test.}
For a specified partition $L_4=P_0\cup P_1\cup P_2$ into $r$-sets,
enumerate choices $F$ of one incidence
per sink with supplies $d_0$. For each sink join its two remaining
suppliers by an undirected edge, giving a multigraph $H_F$ on
$S$, with a loop for two coincident suppliers. A simultaneous
realization of the prescribed star counts exists if and only if
some such $F$ satisfies
\begin{equation}\label{eq:simultaneous}
 \bigl|\,|X\cap P_1|-|X\cap P_2|\,\bigr|
             \le |\delta_{H_F}(X)|\qquad(X\subseteq S),
\end{equation}
where $\delta_{H_F}(X)$ is the undirected boundary. For a partition
satisfying~\eqref{eq:repeat}, such a realization is a three-packing.

Indeed, one endpoint of each edge item of $H_F$ must receive
color one with supplies $d_1$, and the other then receives color
two with supplies $d_2$. Match the edge items to endpoint slots.
The exact neighborhood criterion is
\[
                      |E(H_F[X])|\le d_1(X)\qquad(X\subseteq S).
\]
Necessity follows by taking all internal edges, and sufficiency
by taking the union of endpoints of any collection of items.
All slots are used since $d_1(S)=|E(H_F)|$. With loops counted
once in $E(H_F[X])$ and twice in degrees, we have
\[
        d_1(X)+d_2(X)=2|E(H_F[X])|+|\delta_{H_F}(X)|.
\]
Thus the criterion says $d_2(X)-d_1(X)\le|\delta_{H_F}(X)|$.
Applying it to the complement and using the equal totals gives
the opposite inequality, proving~\eqref{eq:simultaneous} in both
directions. For a loop either incidence can be designated first.
Failure for a single $F$ does not exclude a different first choice.

\paragraph{Exchanges.}
In a coloring satisfying the stars, draw for each sink a directed
edge from its supplier of color $i$ to its supplier of color $j$,
where $i\ne j$. Along a simple directed path from a repeat of $i$
to a repeat of $j$, interchange those two colors at the corresponding
sinks. Interior supplies are unchanged and the endpoint repeat
labels are exchanged. For a path from $u$ to $v$ the change in
the left side of~\eqref{eq:repeat} for $i$ is
$\one_X(v)-\one_X(u)$ and that for $j$ is its negative. A single
repeat cannot move alone because the totals are fixed. A cycle
exchange preserves every repeat inequality but may change the
available paths. An abstract exchange supplies no directed path
by itself, and the calculation gives no descent theorem
(see also~\cite{pw}).

\subsection{A prescribed partition that fails}\label{sec:eriksson}

Eriksson~\cite[Theorem~4.1 and Appendix~A]{eriksson}
gave a $(\tau,\rho)=(3,6)$ graph and a prescribed partition
with a fractional obstruction. We give the graph, a separating
inequality and an alternative packing here. There are 18 sources numbered $0,\ldots,17$
and 24 sinks numbered $0,\ldots,23$ independently. In the table
each entry gives a source $s$, its four sinks in order, and the
colors of these four incidences in an alternative packing.
Read the triples from left to right across each row, then down.
The ordered lists distinguish all 72 arcs.

\begin{center}
\small
\begin{tabular}{@{}rlc@{\qquad}rlc@{\qquad}rlc@{}}
\toprule
$s$ & Sinks & Colors & $s$ & Sinks & Colors & $s$ & Sinks & Colors\\
\midrule
 0 & $1,2,3,16$     & \texttt{0102} &
 1 & $4,5,6,17$     & \texttt{1220} &
 2 & $0,1,7,18$     & \texttt{2201}\\
 3 & $2,3,4,19$     & \texttt{0221} &
 4 & $5,6,7,20$     & \texttt{1012} &
 5 & $0,5,6,7$      & \texttt{1012}\\
\addlinespace
 6 & $0,9,10,11$    & \texttt{0120} &
 7 & $1,12,13,14$   & \texttt{1202} &
 8 & $2,8,9,15$     & \texttt{2100}\\
 9 & $3,10,11,12$   & \texttt{1021} &
10 & $4,13,14,15$   & \texttt{0102} &
11 & $8,13,14,15$   & \texttt{0211}\\
\addlinespace
12 & $8,17,18,19$   & \texttt{2120} &
13 & $9,20,21,22$   & \texttt{2120} &
14 & $10,16,17,23$  & \texttt{1120}\\
15 & $11,18,19,20$  & \texttt{1020} &
16 & $12,21,22,23$  & \texttt{0121} &
17 & $16,21,22,23$  & \texttt{0012}\\
\bottomrule
\end{tabular}
\end{center}

Prescribe instead $P_0,P_1,P_2$ to be the successive blocks of
six sources. Divide the sinks into successive blocks of eight.
Assign every vertex $v$ a row of potentials
$(p_{v0},p_{v1},p_{v2})$ according to its block on its own side,
in order
\[
                  (0,0,0),\qquad(-1,0,0),\qquad(-1,-1,0).
\]
Suppose there were nonnegative shares $x_{sti}$ of the three
colors summing to one on each arc $st$, with color totals
$d_i(s)$ at each source and one per color at each sink. Then
\[
 \begin{aligned}
 \sum_{s,i}d_i(s)p_{si}-\sum_{t,i}p_{ti}
   &=\sum_{st\in A}\sum_i x_{sti}(p_{si}-p_{ti})\\
   &\le\sum_{st\in A}\max_i(p_{si}-p_{ti}).
 \end{aligned}
\]
The left side is $-6-12+8+16=6$. On the right the only positive
maxima occur on the five arcs from source block zero to sink
block two, namely $(0,16),(1,17),(2,18),(3,19),(4,20)$.
Each contributes one, and every other maximum is zero. The
necessary inequality $6\le5$ is impossible. This excludes every
first-factor choice, even with fractional shares.

Here are the finite checks for the cut claims and the other
coloring. For each sink $t$ form the bit mask $B_t$ of its three
sources. For each of the $2^{18}-2$ nonempty proper source masks
$X$ compute
\[
 m(X)=\sum_{t=0}^{23}\one_{\{B_t\subseteq X\}},
       \qquad c(X)=4|X|-3m(X).
\]
In this formula masks are identified with their sets of bits, so
$m(X)=|I(X)|$. For each of the two partitions, the prescribed
one and that read from the repeated digits in the table, test
$|X|+|X\cap P_i|>m(X)$ for all three colors. If $|X|>m(X)$
these six tests are automatic. All tests pass, and the minimum
of $c(X)$ is four, attained exactly on the 18 singletons.
Thus for proper nonempty $X$ even the smallest boundary exceeds
three. Omitting an internal sink adds three. For $X=S$ a boundary
of size three omits exactly one sink. The only tight dicuts are
therefore the 24 sink stars.

Every sink receives each color once in the table, and every source
has positive counts in all three colors. By~\eqref{eq:repeat} this
gives a packing and $\nu=\tau=3$. One can also check a color class
by adding reverse copies of its arcs and testing strong connectivity.
A missed ideal would remain unentered. Conversely, a source
component of a nontrivial condensation after the addition would
give an original ideal missed by the color. Thus even when all tight dicuts are sink stars,
the cut inequalities can admit a partition that cannot be
realized, while a different partition gives a full packing.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}